\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.87in,vmargin=0.78in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A balance criterion for binomial digit descent},pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}

\begin{document}
\begin{center}
{\LARGE\bfseries A balance criterion for binomial digit descent\par}
\vspace{7pt}
Sarvesh Kapre \quad December 13, 2026
\end{center}

\begin{abstract}
An elementary divisibility test characterizes when a five-factor
binomial product descends digit by digit modulo $p^{2r}$ for an odd
prime $p$ and $r=v_p(N)>0$. Two entries of the row $k=1$ force the
entire criterion. Conversely, after combining the products, a single
binomial factor absorbs the harmonic correction at each surviving
index. One specialization gives a short proof of the digit lemma in
Bajaj's proof of the ordinary A376466 supercongruence.
\end{abstract}

\section{A criterion from two entries}

For integers $N\ge1$ and $k\ge0$, put
\[
 F_N(k)=(-1)^k\binom{N-1}{k},\qquad
 G_N(k)=\binom{N+k}{k},\qquad J_N(k)=\binom{N+k-1}{k}.
\]
Fix nonnegative integers $a,b,c,d,m$ and, for $0\le j\le k$, let
\[
 E_N(k,j)=F_N(k)^a G_N(k)^b F_N(k-j)^c G_N(k-j)^d J_N(j)^m.
\]
A factor with exponent zero is one even when the base is zero.

\begin{theorem}\label{thm:test}
Let $p$ be an odd prime dividing $N$, $r=v_p(N)$, and $M=N/p$.
The congruence
\[
 E_N(k,j)\equiv
 \begin{cases}
 E_M(\lfloor k/p\rfloor,j/p)& p\mid j,\\
 0& p\nmid j
 \end{cases}
 \pmod{p^{2r}}
 \tag{1}
\]
holds for every $0\le j\le k$ if and only if
\[
                 m\ge2,\qquad b+d\equiv a+c\pmod{p^r}.
\]
In fact it suffices to test $(k,j)=(1,1)$ and $(1,0)$.
\end{theorem}

At $(1,1)$ the only nonunit factor is $N^m$, which has valuation $mr$.
At $(1,0)$, the proposed lower entry is one and the upper entry is
\[
 (1-N)^{a+c}(1+N)^{b+d}\equiv 1+N(b+d-a-c)\pmod{p^{2r}}.
\]
This proves necessity. In particular, with exponents fixed, the test
holds at every scale and odd prime exactly when $m\ge2$ and $b+d=a+c$.

\paragraph{A fixed scale.}
Take $N=15$, $p=5$, $(a,b,c,d,m)=(0,6,1,0,2)$. The imbalance is five, so
(1) holds modulo $25$ for every entry. With the same $N$ and $p=3$,
the row at $(1,0)$ already fails modulo $9$. This illustrates why the
criterion is a congruence at a single scale.

\clearpage
\section{Combining the factorials}

Work in $\mathbb Z_{(p)}$, the rational numbers with denominators prime
to $p$. For $x\ge0$ define
\[
 H(x)=\sum_{\substack{1\le h\le x\\p\nmid h}}\frac1h .
\]
If $j>0$ is divisible by $p$, the reciprocals of units in any interval
of length $j$ sum to a multiple of $j$ in this ring. Indeed, writing
$t=v_p(j)$, each block of $p^t$ consecutive integers contains each
unit class once. Inversion permutes those classes and opposite classes
cancel modulo $p^t$. This proves the assertion since $j/p^t$ is a unit.

\begin{proof}[Sufficiency in Theorem \ref{thm:test}]
The identities
\[
 F_N(k)=\prod_{h=1}^k(1-N/h),\quad
 G_N(k)=\prod_{h=1}^k(1+N/h),\quad
 jJ_N(j)=N G_N(j-1)\quad(j>0)
\]
show immediately that $p\nmid j$ gives zero in (1), using $m\ge2$.

Suppose $j=p\ell$ and put $q=\lfloor k/p\rfloor$. Separate the factors
with $p\mid h$ from the others. They give $F_M(q)$ and $G_M(q)$,
or the analogous factors at $q-\ell$ for the products at $k-j$.
For $j>0$ use $J_N(j)=(N/j)G_N(j-1)$, where the lower product together
with $N/j=M/\ell$ gives $J_M(\ell)$. For $j=0$ the two $J$ factors
are one. We have factored the product exactly without dividing by the
lower entry, which could be zero.

Each remaining factor is $1\pm N/h$ with $p\nmid h$. Since $N^2$
vanishes modulo $p^{2r}$, multiplying them gives $1+NC$ modulo $p^{2r}$,
where
\begin{align*}
 C&=(b-a)H(k)+(d-c)H(k-j)+mH(j)\\
  &=(b+d-a-c)H(k)+(c-d)\bigl(H(k)-H(k-j)\bigr)+mH(j).
\end{align*}
The first term disappears after multiplication by $N$ by the balance
condition. The remaining terms vanish at $j=0$. At positive $j$ they
sum to $j w$ for some $w\in\mathbb Z_{(p)}$ by the interval observation.
But the lower product contains $J_M(\ell)$, and
\[
                 j J_M(\ell)=N G_M(\ell-1).
\]
Hence the correction contains $N^2$. This gives (1).
\end{proof}

\paragraph{Passing to a sum.}
For every balanced choice satisfying the theorem define
$R_N(k)=\sum_{j=0}^k E_N(k,j)$. The multiples of $p$ in the index set
are in bijection with $0,\ldots,\lfloor k/p\rfloor$. Consequently
\[
 R_N(k)\equiv R_M(\lfloor k/p\rfloor)\pmod{p^{2r}}.
\]
An unbalanced product need not pass the entrywise test even if there
is extra cancellation after summation. The necessity in Theorem
\ref{thm:test} concerns the entries.

\clearpage
\section{The companion row}

The OEIS entry A376466 \cite{bala} concerns
\[
 T(N-1,k)=\sum_{i=0}^{k}\binom{N-1}{i}\binom{N+i-1}{i}\binom{k}{i},
 \qquad
 B(N)=\sum_{k=0}^N(-1)^{N+k}\binom Nk G_N(k)^2 T(N-1,k).
\]
We use the alternative row expression
\[
                 T(N-1,k)=\sum_{j=0}^k J_N(j)^2 F_N(k-j).
\]
To see it set $s=N-1$. Differentiating the power series for
$z^s/(1-z)^{s+1}$ exactly $s$ times and dividing by $s!$ produces
$\sum_{j\ge0}J_N(j)^2 z^j$. Applying the product rule instead and
then multiplying by $(1-z)^s$ gives
\[
  (1-z)^s\sum_{j\ge0}J_N(j)^2 z^j
     =\sum_{i=0}^s\binom si\binom{s+i}{i}\frac{z^i}{(1-z)^{i+1}}.
\]
Equating coefficients proves the claim.

In Theorem \ref{thm:test} choose $(a,b,c,d,m)=(1,2,1,0,2)$ and sum
over $j$. Since $N$ and $M$ have the same parity, the signed kernel
\[
              D_N(k)=(-1)^{N-1}F_N(k)G_N(k)^2 T(N-1,k)
\]
satisfies $D_N(k)\equiv D_M(\lfloor k/p\rfloor)\pmod{p^{2r}}$.
For $p\ge5$ this recovers Lemma 2 of Bajaj \cite{bajaj} by a different
argument. The digit statement includes $p=3$. The further steps
yielding $B(np^r)\equiv B(np^{r-1})\pmod{p^{3r}}$ for $p\ge5$ are
Bajaj's. His shifted counterexample \cite{shift} gives
$B(9)-B(1)=18063466831218978\equiv3\pmod5$.

\paragraph{Verification.}
The \href{https://github.com/sarveshkapre/discoveries/tree/df64222aeef8b3ac95a1e6ee547f3582fc339426/solves/apery-companion-descent}{proof package} checks the linearization,
balance, absorption and summation steps in Lean under the stated
factorizations. The interval lemma and the binomial factorizations have
written proofs. Direct tests on 28 scales and 415 exponent choices
per scale reproduced 1,980 passes and 9,640 failures predicted by
the criterion. The specialized check compares 171,264 individual
summands, with a separate modular scan of 28 tower instances.

\paragraph{Research process.}
Sarvesh Kapre directed the investigation. OpenAI Codex contributed to
the combined-product argument, its extension, the formal proofs,
the calculations and the manuscript.

\end{document}